\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs}
\usepackage[letterpaper,left=1.1in,right=1.1in,top=1.04in,bottom=1.05in,headheight=14pt,headsep=19pt,footskip=28pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,tikz}
\usepackage[unicode,bookmarksopen,colorlinks]{hyperref}
\definecolor{ink}{HTML}{173451}
\definecolor{sea}{HTML}{00685E}
\definecolor{mauve}{HTML}{854020}
\definecolor{muted}{HTML}{43566C}
\hypersetup{pdftitle={How Many Virtual Copies Does Match3 Need?},pdfsubject={Exact recovery of strict counts from uniform replication},linkcolor=ink,citecolor=sea,urlcolor=sea}
\makeatletter
\def\ps@research{%
\def\@oddhead{\small\sffamily\color{muted}MATCH3\hfill Counting after replication}%
\def\@oddfoot{\small\sffamily\color{muted}Match3\quad\textperiodcentered\quad December 2026\hfill\thepage}%
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\sect}[1]{\newpage\section[#1]{\color{ink}#1}}
\newcommand{\lead}[1]{\par\smallskip{\sffamily\bfseries\color{sea}#1}\enspace}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\fl}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\refguide}[1]{\par\vfill{\color{ink!25}\hrule}\smallskip{\small\raggedright\color{muted}\textsf{\textbf{Proof guide}}\enspace #1\par}}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\repourl}{https://github.com/georgevenven/Match3-Research/tree/e84c39477b8cee19325fa1ff3a65acdac42edbd2}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\obs}{\mathcal O}
\newcommand{\mult}[2]{#1^{[#2]}}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[1]{How Many Virtual Copies Does Match3 Need?}{title}
{\sffamily\bfseries\small\color{sea} COMBINATORICS \quad / \quad DECEMBER 2026}\par
\vspace{10pt}
{\sffamily\bfseries\fontsize{23}{27}\selectfont\color{ink}How Many Virtual Copies\\Does Match3 Need?\par}
\vspace{11pt}
{\small\textbf{Abstract.}
Fix a position in a list of \(n\) residues modulo \(M\). How many ordered pairs complete its value to a zero sum using three distinct positions? Replicating each position \(r\) times can create new pairs. We characterize every \(r>1\) for which the three counts at one target copy, separated by integer sums \(0,M,2M\), determine the original answer. For \(M\ge7\), the least factor is the first even integer at least \(n\), with two explicit families requiring two more copies. Larger factors can fail again. In this range of moduli a decoder tests at most two candidates per sum. We also characterize the auxiliary moduli that allow symbol maps to isolate the three sums and derive a shorter simulation by position-free attention at unchanged depth. With two consecutive factors the two totals alone always suffice.\par}

\medskip
{\large\bfseries\color{ink}What two copies conceal\par}
Fix the first position in a list modulo eight. We want two other positions, in order and distinct, whose values sum to seven modulo eight. Double every position and choose one copy of the first position as the target.
\begin{center}
\begin{tabular}{@{}lrrl@{}}
\toprule
Input & Original & Doubled & Pairs giving a match after doubling\\
\midrule
\((1,2,5)\) & \(2\) & \(8\) & A 2 and a 5, in either order\\
\((1,6,6)\) & \(0\) & \(8\) & The spare 1 and any of four 6s\\
\bottomrule
\end{tabular}
\end{center}
The spare 1 in the second list is a copy of the target. Every match in either list has ordinary sum eight including the target. Even reporting the three sums separately leaves the same observation \((0,8,0)\) on these inputs.

\lead{More copies need not help.}
At length 35 modulo nine, 36 copies per row suffice on every input. So do 68 and 70. With 69 copies, two lists give the same target value and observations, yet their answers differ by 68.

\begin{center}
\begin{tikzpicture}[x=.99cm,y=.74cm,font=\sffamily\small]
\foreach \k/\a/\b in {0/61/0,1/62/1,2/63/0,3/64/1,4/65/0,5/66/1,6/67/0,7/68/1,8/69/0,9/70/1,10/71/1,11/72/1,12/73/1}{
  \ifnum\b=1 \def\shadecolor{sea}\def\signum{\(\checkmark\)}
  \else \def\shadecolor{mauve}\def\signum{\(\times\)}\fi
  \fill[\shadecolor!9,rounded corners=2pt] (\k-.46,-.58) rectangle (\k+.46,1.02);
  \node[text=ink] at (\k,.59) {\a};
  \node[text=\shadecolor] at (\k,-.13) {\signum};
}
\end{tikzpicture}\par
{\small\color{muted}\textbf{Figure 1.} Recovery at \(n=35,\ M=9\). Each column gives \(r\). A cross marks a collision.}
\end{center}

\lead{Why replicate?}
A position-free network using exact softmax means can simulate a longer solver on the original rows. Its readout must then undo the new matches. Volume II of \emph{Additive Matching}~\cite{repo} uses \(r-1>n^2\). We ask exactly when this readout is possible.
\sect{Which factors work?}\label{sec:rule}
Fix \(n,M\ge1\) and \(x\in\{0,\ldots,M-1\}^n\). Put \(t=x_i\) at target \(i\). Its \emph{strict count} is
\[
 C_i(x)=\#\{(j,k): i,j,k\text{ pairwise distinct},\quad t+x_j+x_k\equiv0\pmod M\}.
\]
Positions may have equal values. The Boolean Match3 predicate of Sanford, Hsu and \mbox{Telgarsky}~\cite[Eq.~(2)]{sht} allows index reuse. Here reuse will always be explicit.

\lead{Observations.}
Use the displayed representatives in all ordinary sums. A match has sum \(wM\) for exactly one \(w\in\{0,1,2\}\). Write \(C^{(w)}\) for the number of matches with that sum at the fixed target, so \(C_i(x)=\sum_w C^{(w)}\). Replace every position by \(r\) distinct copies and fix one copy of \(i\). Write \(V_w\) for the strict branch counts there. The parameters \(n,M,r\) are public. A factor \(r\ge2\) \emph{works} if a single function of \((V_0,V_1,V_2)\) returns \(C_i(x)\) for all lists and targets. The \emph{informed} version also supplies \(i,t\). Neither version sees other rows or network states. With \(r=1\) the answer is already the sum.

Define the integers
\[
 m=n-1,\qquad h=\begin{cases}1&r\text{ odd},\\2&r\text{ even},\end{cases}
 \qquad b=rh .
\]
Say the \emph{center obstruction} \(\obs\) holds if
\begin{equation}\label{eq:obstruct}
  3\mid M,\qquad 3\mid b,\qquad
  2d(d+2)\le m^2+2h\quad\text{for }d=b/3.
\end{equation}
\begin{thm}[Recovery from one factor]\label{thm:rule}
For \(M\ge4,\ r\ge2\), recovery from the counts alone is possible if and only if
\begin{equation}\label{eq:rule}
 \neg\obs\quad\text{and}\quad
 \begin{cases}
        b>2m & M\ne6,\\
        r\ge n & M=6.
 \end{cases}
\end{equation}
The informed version admits exactly one further case, \(M=4,\ r=2n-3\).
For \(M=1,2\) every factor works. For \(M=3\) both versions have the same finite disjointness test in Section~\ref{sec:tiny}.
\end{thm}

\lead{Reading the test.}
For \(M\ge7\) the size condition means \(r\ge n\) for an even factor, \(r\ge2n-1\) for an odd one. In Figure 1 the odd factor 67 fails this first test. The next odd factor 69 passes it but meets the center obstruction with \(d=23\). At 71 the obstruction is absent.

The first step in the proof is to decide what a single observed number can mean. Parity forces potential corrections to be spaced \(b\) apart. A target that can match itself in all three slots needs a second test, giving~\eqref{eq:obstruct}. Sections~\ref{sec:records}--\ref{sec:collision} prove the main case \(M=5\) or \(M\ge7\). Section~\ref{sec:minimum} gives the minimum. Sections~\ref{sec:six}--\ref{sec:tiny} settle the small alphabets.

Section~\ref{sec:maps} answers a separate question. When can three calls to a modular solver supply exactly these observations? The resulting applications appear in Sections~\ref{sec:network} and~\ref{sec:two}.

\refguide{\code{AllFactors.every}, \code{AllFactors.test\_iff}, \code{AllFactors.complete}. The guide names Lean declarations. All mathematical arguments are given here.}
\sect{The correction for repeated indices}\label{sec:records}
Fix a branch, put \(T=wM\) and write \(v=V_w\). Count positions in the original list, allowing reuse, by
\[
\begin{aligned}
 U&=\#\{(j,k):t+x_j+x_k=T\}, & A&=\#\{j:2t+x_j=T\},\\
 F&=\#\{j:t+2x_j=T\}, & e&=\ind{3t=T},\qquad D=2A+F .
\end{aligned}
\]
The forbidden events \(j=i,k=i,j=k\) have sizes \(A,A,F\). Each pairwise intersection and the triple intersection have size \(e\). Replication scales unrestricted pairs by \(r^2\), single positions by \(r\), and leaves the all-equal event fixed. This gives the identity from~\cite{repo} together with a parity constraint.
\begin{equation}\label{eq:poly}
 C^{(w)}=U-D+2e,\qquad v=r^2U-rD+2e,\qquad U\equiv D\pmod2.
\end{equation}
Exchanging the partners in a strict pair gives a fixed-point-free involution. Thus \(C^{(w)}\) is even, proving the congruence.

On the first page the branch for sum eight has \((U,D,e)=(2,0,0)\) in the first list and \((4,4,0)\) in the second. Their count polynomials \(2r^2\) and \(4r^2-4r\) meet at \(r=2\).

\lead{Two bounds.}
If \(e=0\), the positions counted by \(A\) and \(F\) are disjoint and exclude \(i\), since any violation would force \(3t=T\). Hence \(0\le D\le2m\). If \(e=1\), write \(a\) for the multiplicity of \(t\). Both \(A\) and \(F\) equal \(a\). Every other contributing pair straddles \(t\), so
\begin{equation}\label{eq:center}
 D=3a,\qquad 1\le a\le n,\qquad a^2\le U\le a^2+(n-a)^2/2 .
\end{equation}
Indeed, \(\ell\) entries below and \(s\) above contribute at most \(2\ell s\le(\ell+s)^2/2\). If \(3\nmid M\), a center requires \(t=0\), whence \(U=a^2\).

\begin{lem}[Uniqueness]\label{lem:unique}
Suppose \(n\ge3,\ b>2m\) and \(\obs\) fails. Each actual \(v\) determines \(U,D,e\) uniquely by the conditions above.
\end{lem}
\begin{proof}
Here \(r\ge4\). Set \(E=v\bmod r=2e\) and \(z=\fl{v/r}=rU-D\). Two different candidates, ordered by \(U<U'\), would give
\[
 k=U'-U>0,\qquad D'-D=rk,\qquad h\mid k .
\]
Indeed \(k\equiv rk\pmod2\). If \(e=0\), the gap is at least \(b>2m\), impossible. At a center, \(D'-D\le3m<2b\), forcing \(k=h\) and \(a'=a+d\) with \(3d=b\). If \(3\nmid M\), distinct positive squares differ by at least three, yet \(h\le2\). Otherwise~\eqref{eq:center} gives
\[
 2d(2+d)\le2d(2a+d)\le(n-a)^2+2h\le m^2+2h .
\]
This is exactly the remaining condition for \(\obs\).
\end{proof}

\refguide{\code{ReplicateDiagonal.split}, \code{ShortTransfer.replica}, \code{CopyTest.off\_bound}, \code{CopyTest.spacing}, \code{CopyTest.overlap\_of\_center}, \code{CopyTest.unique}.}
\sect{Reading a count and forcing a tie}\label{sec:decoder}
For \(n\le2\) the answer is always zero. In the range of Lemma~\ref{lem:unique}, the following decoder uses at most two candidates per branch. Compute \(z,E\) as in the proof and set
\[
 c=\begin{cases}0&E=0,\\3&E=2,\end{cases}\qquad
 p=\begin{cases}0&r\text{ odd},\\z\bmod2&r\text{ even}.\end{cases}
\]
Take the first possible unrestricted count on the appropriate arithmetic progression,
\begin{equation}\label{eq:base}
 U_0=p+h\fl{\frac{z+c+b-1-rp}{b}}.
\end{equation}
Indeed \(U\equiv p\pmod h\) follows from \(z=rU-D\) and parity. Formula~\eqref{eq:base} gives \(c\le rU_0-z<c+b\). The interval for \(D\) starts at \(c\) and has width at most \(3m<2b\). Only \(U_0,U_0+h\) need testing.

For each trial put \(D=rU-z\). Check parity and the off-center bound if \(E=0\), or parity and all center conditions if \(E=2\), including \(U=a^2\) when \(3\nmid M\). Exactly one trial passes. Return \(U+E-D\) and sum over the branches. This is a bounded number of integer operations. The bit cost depends on the input sizes.

\lead{A numerical check.}
With \(n=35,\ M=9,\ r=68,\ v=2{,}667{,}778\), we get \(z=39{,}232\) and \(E=2\). Formula~\eqref{eq:base} gives \(U_0=578\). The two corrections are 72 and 208. The latter exceeds \(3n\). The first has \(a=24\) and returns \(578+2-72=508\).

\lead{Factors below the length.}
We now show that the restrictions really are necessary. Write \(\mult{x}{k}\) for \(k\) occurrences of \(x\). For \(M\ge4,\ 2\le r<n\), take \(k=r-1,\ s=n-r-1\) and target the first position of
\[
 X=(1,0,\mult{(M-1)}{k},\mult{1}{s}),\qquad
 Y=(1,\mult{(M-2)}{r},\mult{0}{s}).
\]
All hits have sum \(M\). In \(X\) the partners are 0 and \(M-1\). In \(Y\) they are 1 and \(M-2\). Thus \((U,D,e)\) equals \((2k,0,0)\) and \((2r,2r,0)\), respectively. Both give \(v=2r^2(r-1)\), while their original counts differ by \(2(r-1)\).

\lead{The remaining short odd factors.}
Let \(M=5\) or \(M\ge7\), \(r=2k+1\le2n-3\). Take \(t=1\) for odd \(M\) and \(t=2\) for even \(M\), so \(3t<M\). Put \(s=n-k-2\) and use
\[
 X=(t,0,\mult{(M-t)}{k},\mult{t}{s}),\qquad
 Y=(t,(M-t)/2,\mult{(M-2t)}{k},\mult{0}{s}).
\]
Since \(t<(M-t)/2<M-2t\), the three positive values in \(Y\) are distinct. Again only sum \(M\) occurs. Here \(X\) has \((2k,0,0)\). In \(Y\), the \(k\) partners of \(t\) and the single midpoint paired with itself give \((r,r,0)\). Equation~\eqref{eq:poly} gives equal observations and original counts \(r-1,0\). This covers the rest of \(b\le2m\).

\refguide{\code{CopyTest.base\_band}, \code{CopyTest.choices}, \code{CopyTest.read\_correct}, \code{CopyTest.restore}, \code{Six.below\_length}, \code{CopyTest.low\_failure}.}
\sect{Every center obstruction is attainable}\label{sec:collision}
Suppose \(M\ge7,\ b>2m\) and~\eqref{eq:obstruct} holds. Then \(t=M/3\ge3\) is an available target. We want two lists with respective multiplicities \(1,1+d\) of \(t\), so their corrections differ by \(3d=b\). To make the unrestricted counts differ by only \(h\), we have to supply the right number of pairs on opposite sides of \(t\).

\begin{lem}[Fitting the pairs]\label{lem:cross}
Set \(P=(d(d+2)-h)/2\). There are nonnegative integers \(i,j,Q\) satisfying
\[
 i+j=m,\qquad ij=P+Q,\qquad d+1+Q\le m.
\]
\end{lem}
\begin{proof}
Since \(3d=rh\), \(d\) has the parity of \(h\). Thus \(P\) is a positive integer. We have \(d^2\le2P\) and \(4P\le m^2\). Choose the least \(i\) with \(i(m-i)\ge P\) in \(0\le i\le\fl{m/2}\). This is possible since the maximum product is \(\fl{m^2/4}\). Put \(j=m-i\), \(Q=ij-P\). Then \(i\ge1\) and
\[
 (i-1)(j+1)<P,\qquad 0\le Q\le j-i=m-2i .
\]
If \(2i\le d\), then \(m<3d/2\) yields
\[
 ij < i(3d/2-i)\le (d/2)(3d/2-d/2)=d^2/2\le P .
\]
The middle inequality uses monotonicity up to \(d/2\). Hence \(2i\ge d+1\), as required.
\end{proof}

\lead{Realization.}
Use the following multiplicities and put the target first in both lists. In this table \(i,j\) denote multiplicities, independently of the position labels in the definition of \(C_i(x)\).
\begin{center}
\begin{tabular}{@{}crrrrcc@{}}
\toprule
List & \(t\) & \(t-1\) & \(t+1\) & \(t-3\) & \(U\) & \(D\)\\
\midrule
\(X\) & \(1\)& \(i\)& \(j\)& \(0\)& \(1+2ij\)& \(3\)\\
\(Y\) & \(1+d\)& \(1\)& \(Q\)& \(m-d-1-Q\)& \((1+d)^2+2Q\)& \(3(1+d)\)\\
\bottomrule
\end{tabular}
\end{center}
The only possible multiple of \(M\) in a triple through \(t\) is \(M\), and \(t-3\) has no partner. Both lists have \(e=1\). Now \(U_Y-U_X=d(d+2)-2P=h\) and \(D_Y-D_X=rh\). Thus the replicated counts agree by~\eqref{eq:poly}, but \(C_X-C_Y=(r-1)h>0\). This proves both directions of Theorem~\ref{thm:rule} for \(M=5\) or \(M\ge7\), even with the target supplied.

\lead{The missing factor in Figure 1.}
At \(n=35,\ M=9,\ r=69\) take \(d=23,\ P=287,\ (i,j,Q)=(16,18,1)\). Both observations are \((0,2{,}746{,}892,0)\). The original counts are 576 and 508. At \(r=68\) their middle counts are \(2{,}667{,}846\) and \(2{,}667{,}778\).

The same construction at \(M=9\) gives a collision at \(n=r=42\), with answers 840 and 758. At \(n=59,\ r=60\) it gives answers \(1{,}680\) and \(1{,}562\). These are the first failures of the rounded even factor in the two families below.

\refguide{\code{CopyTest.demand}, \code{CopyTest.crossing}, \code{CopyTest.center\_failure}, \code{CopyTest.necessary}, \code{CopyTest.spectrum}.}
\sect{The least factor}\label{sec:minimum}
The minimum has a shorter description than the set of all working factors. For instance, at length 59 modulo nine, factors 60 and 61 fail for different reasons. The first gives a center collision and the second admits the short odd construction.

\begin{cor}[Minimum for the three counts]\label{cor:min}
Let \(M\ge4,\ M\ne6\), and \(s=2\ceil{n/2}\). The least factor \(r\ge2\) that works is
\[
 \begin{cases}
 s+2 &3\mid M,\ n=6q,\ q\ge7,\\
 s+2 &3\mid M,\ n=6q-1,\ q\ge10,\\
 s &\text{otherwise}.
 \end{cases}
\]
For \(M=6\) the minimum is 2 at \(n=1\). At \(n\ge2\) it is \(n+1\) if \(3\mid n\) and (\(n\) is odd or \(n\ge42\)). Otherwise it is \(n\). Supplying the target changes a minimum only at \(M=4,n=3\), reducing it from 4 to 3.
\end{cor}
\begin{proof}
For \(n\le2\) the least permitted factor is 2. For \(n\ge3,\ M\ne6\), the first even factor with \(b>2m\) is \(s\), and the first odd one is \(2n-1>s\). At \(r=s\), an obstruction requires \(3\mid M\) and \(s=6q\). Substituting \(h=2,\ d=4q\) into~\eqref{eq:obstruct} gives
\[
 \begin{array}{lll}
 n=6q   & 4q^2-28q+5\ge0 &\Longleftrightarrow q\ge7,\\
 n=6q-1 & 4q^2-40q+8\ge0 &\Longleftrightarrow q\ge10
 \end{array}
 \qquad(q\ge1).
\]
In these cases \(s+1\le2m\) is odd and fails. The even \(s+2\) works since it is prime to three.

For \(M=6\), apply~\eqref{eq:rule} at \(r=n\). A failure requires \(3\mid n\). With \(n\) even the first calculation applies. With \(n=3d\) odd the inequality reduces to \(7d^2-10d+3=(7d-3)(d-1)\ge0\). In each failure \(3\nmid n+1\), so \(n+1\) works. Finally \(2n-3<s\) with \(2n-3\ge2\) occurs only at \(n=3\). The next two sections prove the small cases used here.
\end{proof}

\begin{center}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Length \(n\) & 3 & 5 & 35 & 41 & 42 & 58 & 59 & 60\\
\midrule
\(M=8\) & 4 & 6 & 36 & 42 & 42 & 58 & 60 & 60\\
\(M=9\) & 4 & 6 & 36 & 42 & 44 & 58 & 62 & 62\\
\(M=6\) & 4 & 5 & 35 & 41 & 43 & 58 & 59 & 61\\
\bottomrule
\end{tabular}\par
{\small\color{muted}Least factors with the three counts alone.}
\end{center}

\lead{Including equality matters.}
At \(n=83,\ M=9,\ r=171\) the two sides in~\eqref{eq:obstruct} both equal \(6{,}726\). The construction has \(i=j=41,\ Q=0\) and gives original counts \(3{,}362\) and \(3{,}192\) at the same replicated middle count \(98{,}336{,}972\).

\refguide{\code{ExactTransfer.least}, \code{CopyTest.least}, \code{AllFactors.minimum\_six}, \code{AllFactors.least}, \code{Four.target\_iff}.}
\sect{Why the test changes at six symbols}\label{sec:six}
For \(M=6\), the collision below the length still applies. Suppose \(r\ge n\ge3\). If \(r=3\) then \(n=3\) and \(\obs\) holds. The lists \((2,1,3)\) and \((2,2,1)\) at their first positions give \((0,20,0)\) with answers 2 and 0. Take \(r\ge4\) for the uniqueness argument.

\lead{The three remainders reveal parity.}
Some branch has \(V_w\bmod r=2\) precisely if \(3t\) is a multiple of six, that is, if \(t\) is even. This tells us which off-center bound to use in every branch with \(e=0\).

If \(t\) is even, then \(2t+x_j=6w\) would force \(x_j\equiv t\pmod6\), hence equality and a center. Thus \(A=0\) and \(D\le m<r\). If \(t\) is odd, \(t+2x_j\) is odd, so \(F=0\). Then \(D\) and \(U\) are even, and a correction gap would be at least \(2r>2m\). Either way there is no off-center tie.

At a center a tie has \(D'-D=rk\le3m<3r\) and \(h\mid k\). The case \(k=h\) gives~\eqref{eq:obstruct} as before. The sole extra possibility is \(r\) odd and \(k=2\). Since \(3\mid 2r\), put \(r=3d\). The multiplicities differ by \(2d\), and~\eqref{eq:center} gives
\[
 2(2d)(2d+2)\le m^2+4 .
\]
This implies \(2d(d+2)\le m^2+2\) for \(d\ge1\). Therefore failure of \(\obs\) ensures uniqueness. To decode, try \(U=\fl{z/r}+j\) for \(j=0,1,2,3\). These cover \(0\le D\le3n\le3r\). Set \(D=rU-z\) for each trial. Check \(U\equiv D\pmod2\), \(D\ge0\), and the applicable off-center or center conditions, using the parity of the target for all three branches. Return \(U+2e-D\) for the unique passing trial in each branch and sum.

\lead{Realizing the obstruction.}
Use \(t=2\) in the table of Section~\ref{sec:collision}, replacing the padding by zeros in both lists. They cannot contribute since the largest partner is 3. It suffices to have \(i+j\le m,\ ij=P+Q,\ d+1+Q\le m\). Lemma~\ref{lem:cross} supplies these when \(2m<3d\).

If \(3d\le2m\), then \(r\ge n\) forces \(r=3d\) odd. Write \(d=2l+1\). Now \(P=2l^2+4l+1\) and \(m\ge3l+2\). Use the following integer choices.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Condition & \(i\) & \(j\) & \(Q\)\\
\midrule
\(m\ge3l+3\) & \(l+1\) & \(2l+2\) & \(1\)\\
\(m=3l+2,\ l=0\) & \(1\) & \(1\) & \(0\)\\
\(m=3l+2,\ l\ge4\) & \(l+3\) & \(2l-1\) & \(l-4\)\\
\bottomrule
\end{tabular}
\end{center}
At \(m=3l+2\), \(4P\le m^2\) says \(l(l-4)\ge0\). The rows exhaust the possibilities and satisfy all three requirements by substitution. Thus every obstruction gives two lists with identical observations even at the same target.

\lead{An early difference.}
At \(n=5,\ r=5\) there is no center obstruction and the remainders settle the off-center alternatives. Thus this factor works modulo six. For modulus seven it fails by the short odd construction in Section~\ref{sec:decoder}.

\refguide{\code{Six.flag}, \code{Six.off}, \code{Six.gap\_two}, \code{Six.unique}, \code{Six.pick\_correct}, \code{Six.products}, \code{Six.necessary}, \code{Six.spectrum}.}
\sect{When the target value helps}\label{sec:four}
For \(M=4\), \(\obs\) is impossible. Lemma~\ref{lem:unique} gives recovery for \(b>2m\), and every \(r<n\) fails by Section~\ref{sec:decoder}. The remaining cases are odd factors \(r=2k+1\) in \([n,2n-3]\).

\lead{A common target up to the penultimate odd factor.}
For \(r\le2n-5\) put \(s=n-k-3\ge0\). Consider the first position of
\[
 X=(\mult{2}{k+1},0,1,\mult{3}{s}),\qquad
 Y=(2,\mult{0}{k+2},\mult{3}{s}).
\]
In the branch for sum four the partner values are \(0,2\) in either order or \(1,1\). Thus
\[
 (U_X,D_X)=(2k+3,3),\qquad (U_Y,D_Y)=(2k+4,2k+4).
\]
Both self indicators vanish. The other branches agree, since only pairs of 3s can contribute. The gap in \(D\) is \(r\), and the gap in \(U\) is one. Hence the observations agree while the original counts differ by \(r-1\).

\lead{At the last odd factor below the cutoff.}
Take \(r=2n-3,\ k=n-2\). With different targets the same gaps are possible using
\[
 X=(1,0,\mult{3}{k}),\qquad Y=(2,\mult{0}{k},1).
\]
Only sum four occurs, with \((U_X,D_X)=(2k,0)\), \((U_Y,D_Y)=(2k+1,2k+1)\). For instance, at \(n=3\) the common observation is \((0,18,0)\). The answers are 2 and 0.

\lead{Why knowledge of the target rules out all ties at this factor.}
Here \(r=2m-1\ge3\), so the self indicator is visible. A center requires \(t=w=0\). Its observed count \((ra-1)(ra-2)\) is strictly increasing in \(a\ge1\). If \(t\) is odd, \(F=0\), and parity forces correction gaps at least \(2r>2m\). For even \(t\) off center, \(A=0\) and \(D\le m<r\) except at \(t=2,\ w=1\). Indeed \(4w-2t\) is then the only available off-center partner for \(t\).

In the exceptional branch let \(a,b_0,c_1\) be the numbers of 2s, 0s and 1s. Then
\[
 U=2ab_0+c_1^2,\qquad D=2b_0+c_1,\qquad a+b_0+c_1\le n,\quad a\ge1 .
\]
A tie forces the smaller \(D\le1\) and the larger \(D\ge2m-1\), since both are in \([0,2m]\). In the first case \(b_0=0,\ c_1\le1\). In the second, \(2(a-1)+c_1\le2m-D\le1\), so \(a=1,\ c_1\le1\). Both extremes give \(U=D\), making \(z=(r-1)D\) injective. This proves the informed exception and completes the classification for \(M\ge4\).

For an explicit search use \(U=\fl{z/r}+j\) with \(0\le j\le3\), as \(r\ge n\). Test \(D=rU-z\) against the stated restrictions. In the exceptional branch impose \(U=D\) at the two extremes. The same uniqueness proof applies to these tests.

\refguide{\code{Four.common}, \code{Four.different}, \code{Four.counts\_iff}, \code{Four.info}, \code{Four.ordered}, \code{Four.correct}, \code{Four.target\_iff}.}
\sect{One, two or three symbols}\label{sec:tiny}
Write \(f_r(a)=(ra-1)(ra-2)\) for \(a\ge1\). This counts ordered pairs of distinct partners among \(ra\) copies of a symbol, excluding one designated copy. For \(r\ge2\) it increases strictly with \(a\), and vanishes only at \(r=2,\ a=1\).

\lead{One or two.}
At \(M=1\) the answer is \(f_1(n)\). At \(M=2\) let \(a,b\) count the zeros and ones. The third observation is always zero. The first two and the desired answer are
\[
\begin{array}{c|ccc}
 t&V_0&V_1&C_i\\ \hline
 0 & f_r(a) & rb(rb-1) & f_1(a)+b(b-1)\\
 1 & 0 & 2ra(rb-1) & 2a(b-1).
\end{array}
\]
Within a row of the table the observations determine \(a\). For \(t=1\), two distinct roots in \(a\) with \(b=n-a\) would sum to \(n-1/r\), impossible for integers. A tie between the rows requires \(r=2\) and a singleton zero in the first row. Write the second row's multiplicities as \(a,j+1\), so \(n-1=a+j\). Equating \(V_1\) gives
\[
 a(2a-3)+j(2j-1)=0 .
\]
The only solutions are \((0,0),(1,1)\). The original answers agree in each case.

\lead{Three.}
For \(M=3\) form the finite sets, indexed by \(1\le a\le n\),
\begin{equation}\label{eq:sets}
 S_a=\{f_r(a)+2r^2 b(n-a-b):\ 0\le b\le n-a,\ b\in\Z\}.
\end{equation}
\textbf{The factor works if and only if the sets are pairwise disjoint.}
For target 1 let \(a\) count the ones and \(b\) the zeros. Only \(V_1\) can be nonzero, and all elements of \(S_a\) arise. Pairing two 1s or a 0 and a 2 gives
\[
 C_i=f_1(a)+2b(n-a-b),\qquad
 r^2 C_i+3r(r-1)a+2=V_1+2r^2.
\]
A common element for different \(a\)'s forces different answers at the same target. Under disjointness \(V_1\) identifies \(a\), hence the answer.

For target 0 or 2 let \(a\) now count that target symbol. The corresponding edge observation \(V_0\) or \(V_2\) is \(f_r(a)\) and the opposite edge is zero. The middle count is \(2r^2\) times the product of the other two multiplicities. If the edge is positive, recover \(a\) there and return \(f_1(a)+V_1/r^2\). If it vanishes, \(r=2,\ a=1\), exactly the same data and answer as a middle target with that multiplicity.

There are \(O(n^2)\) entries to compare per factor. For \(n\ge3\), one of the two even integers in \([n,n+3]\) is prime to three, so Lemma~\ref{lem:unique} guarantees a working factor. For \(n\le2\) take 2. These bounds allow a finite search for the minimum. At \(n=7,\ r=2\), \(S_1\) and \(S_5\) both contain 72, giving answers 18 and 12.

\refguide{\code{Tiny.unary}, \code{Tiny.one\_injective}, \code{Tiny.mixed}, \code{Tiny.binary}, \code{Ternary.cases3}, \code{Ternary.realize}, \code{Ternary.criterion}.}
\sect{How large must the auxiliary alphabet be?}\label{sec:maps}
To obtain the observations from a modular solver, choose three maps \(g_w\) from \(\{0,\ldots,M-1\}\) to \(\Z/B\Z\), \(B\ge1\). We require, for every triple of symbols,
\begin{equation}\label{eq:iso}
 g_w(x)+g_w(y)+g_w(z)=0\quad\Longleftrightarrow\quad x+y+z=wM
\end{equation}
where equality on the right is in the integers and on the left is modulo \(B\). We call such maps \emph{isolating}. Volume II~\cite{repo} takes \(3x-wM\) modulo \(B\) with \(B\ge9M\). Indeed \(|3(x+y+z-wM)|<9M\).

\begin{thm}[Sharp auxiliary alphabet]\label{thm:maps}
For \(M\ge3\), isolating maps exist exactly when
\begin{equation}\label{eq:size}
 K>2M-3,\qquad K=
 \begin{cases}
 B/3 & 3\mid B\ \text{and}\ 3\nmid M,\\
 B &\text{otherwise}.
 \end{cases}
\end{equation}
For \(M=1,2\) they exist exactly when \(B\nmid 3M\).
\end{thm}
\begin{proof}
Let \(M\ge3\). Write \(g=g_1\). For \(0\le x\le M-2\), compare the two hits
\[
 (x+1,0,M-x-1),\qquad (x,1,M-x-1).
\]
They force \(g(x+1)-g(x)=g(1)-g(0)\). Hence \(g(x)=c+ax\) with \(3c+Ma=0\). In every case \(Ka=0\). This is immediate if \(K=B\). Otherwise \(3Ka=0\) and \(MKa=-3Kc=0\), so coprimality gives the assertion. If \(K\le2M-3\), the sum \(M+K\) lies in \([0,3M-3]\). Every integer in this interval is the sum of three symbols. Such a triple would give a spurious zero in the middle branch.

Conversely~\eqref{eq:size} ensures \(B\ge4\). Take \(g_0(x)=\ind{x\ne0}\). In branch one put \(y=x\), and in branch two put \(y=\max(1,x)\). Use
\[
 g_w(x)=\begin{cases}
 y-wM/3 &3\mid M,\\
 3y-wM &3\nmid M .
 \end{cases}
\]
Raising zeros to one preserves the test for sum \(2M\), since a triple containing a zero then sums to at most \(2M-1\). The adjusted sum differs from \(wM\) by at most \(2M-3\) in absolute value in either branch. The modular test is divisibility of this difference by \(K\), so it is exact.

At \(M=1\), the empty middle branch requires \(B\nmid3\). At \(M=2\), \(g_1(0)=-2g_1(1)\) and \(3g_1(0)\ne0\) require \(B\nmid6\). For sufficiency keep \(g_0\), take constant 1 on empty branches and use \(g_1(0)=-2,\ g_1(1)=1\) at \(M=2\). Its possible sums are \(-6,-3,0,3\), as required.
\end{proof}
Thus the size test and Theorem~\ref{thm:rule} are jointly necessary and sufficient for isolating maps followed by a decoder. Every such choice of maps gives the same three counts.

\refguide{\code{LaneMap.affine}, \code{LaneMap.period\_zero}, \code{LaneMap.lower}, \code{LaneMap.upper}, \code{LaneMap.full\_size}, \code{LaneMap.observations}, \code{AllFactors.complete}.}
\sect{A transfer for position-free attention}\label{sec:network}
A solver is designed for a fixed length and modulus. It embeds each symbol without any position input. Each of \(\ell\) layers has width \(f\) and \(H\) heads. Linear query and key projections give dot-product scores \(s_j\) for the current row. For a coordinate \(v_j\) of the value projection, the head returns
\begin{equation}\label{eq:head}
 q\left(\frac{\sum_j \exp(s_j)v_j}{\sum_j \exp(s_j)}\right),\qquad q(0)=0.
\end{equation}
A shared row function of the coordinatewise sum of the heads gives the next state. A final local map reads a nonnegative integer. Maps may depend on the public parameters. Use the cost \(W=fHp\ell\) of~\cite{repo}. One common set of at most \(2^p\) scalars including zero covers all states, matrices, projections, logits, head outputs and head sums on all valid inputs. Internal arithmetic of~\eqref{eq:head} and local maps is free.

\begin{thm}[Virtual length]\label{thm:length}
For \(M\ge3\), choose \(L=nr\) as below. A solver at length \(L\) and modulus \(L+1\) gives a solver for the same task at \(n,M\), using \(n\) rows, the same depth and scalar set, and cost \(9W\). One may take
\[
 \begin{array}{ll}
 L<2M-3+2n &\text{for reuse decision or ordered reuse counts},\\
 L<\max(n^2,2M-3)+4n &\text{for ordered strict counts}.
 \end{array}
\]
\end{thm}
\begin{proof}
With \(r\) uniform copies, both sums inside~\eqref{eq:head} scale by \(r\)~\cite{zx,gupta}. Induction over layers identifies each short state with the state at every corresponding long copy. For each of the three maps from Theorem~\ref{thm:maps}, use one disjoint set of coordinates and heads. Extend the projection matrices by zero. Every head contributes zero outside its own coordinates by \(q(0)=0\), so summation mixes no branches. Each stored scalar is zero or occurs in a valid long run. Width and head count triple. The local readout combines the three counts, or takes the disjunction for reuse decision. A reuse count scales by \(r^2\), so divide its total by \(r^2\).

Set \(u=\ceil{(2M-3)/n}\). Then \(2M-3\le nu<2M-3+n\). For reuse choose \(r=u\) or \(u+1\) with \(3\nmid nr+1\). For strict counts choose one of the two even integers in \([s,s+3]\), \(s=\max(n,u)\). If \(3\mid M\), avoid \(3\mid r\). Otherwise avoid \(3\mid nr+1\). Each restriction excludes at most one residue class of \(r\) modulo three, so a choice remains.

In all cases \(K=nr+1>2M-3\). The strict choice gives \(b=2r>2m\) with no obstruction. Apply Lemma~\ref{lem:unique} and the decoder, or return zero for \(n\le2\). Multiplication by \(n\) gives the bounds.
\end{proof}

\lead{The actual minimum.}
For \(n=100,\ M=10{,}000,\ B=100r+1\), the smallest working factor with isolating maps is 201. Through 199 the modulus is too small. At 200, \(K=6{,}667\). At 201, \(K=20{,}101\) and \(r>2m\), giving \(20{,}100\) virtual positions.

\refguide{\code{ReplicateLayers.boundary}, \code{TileBlocks.resources}, \code{TileWords.fits}, \code{LaneMap.transfer}, \code{LaneMap.strict\_length}, \code{LaneMap.reuse\_length}, \code{AllFactors.transfer}.}
\sect{Two consecutive factors}\label{sec:two}
A second length changes the recovery problem. Write \(V(r)=\sum_w V_w\) for the total replicated strict count. At each length the maps need only satisfy~\eqref{eq:iso}. The auxiliary moduli and maps may differ between lengths.

\begin{thm}[Cancellation]\label{thm:two}
For every \(n,M\ge1,\ r\ge2\), at copies of the same original target,
\begin{equation}\label{eq:cancel}
 \boxed{\displaystyle C_i(x)=V(r)-(r-1)\fl{\frac{V(r+1)}{r+1}} .}
\end{equation}
\end{thm}
\begin{proof}
Sum~\eqref{eq:poly} over the three branches, writing \(U,D\) for their respective totals. The constant term \(E\) is 0 or 2, since at most one branch can have \(3t=wM\). Thus
\[
 V(r)=r^2U-rD+E,\qquad \fl{\frac{V(r+1)}{r+1}}=(r+1)U-D
\]
because \(E<r+1\). Substitution leaves \(U-D+E=C_i(x)\).
\end{proof}

\lead{Example.}
In the two lists on the first page, the totals at factors 2 and 3 are \((8,18)\) and \((8,24)\). Formula~\eqref{eq:cancel} returns \(8-6=2\) and \(8-8=0\). At \(n=3,\ M=8\), neither factor works universally by itself, even with all three counts and the target.

\lead{Length bound.}
For \(M\ge3\) keep \(u=\ceil{(2M-3)/n}\) and put \(a=\max(2,u)\). Among \(a,a+1,a+2\) choose \(r\) such that neither \(nr+1\) nor \(n(r+1)+1\) is divisible by three. This excludes at most two residue classes. Both moduli satisfy Theorem~\ref{thm:maps}. The longer virtual length satisfies
\[
 n(r+1)\le n(a+3)\le\max(5n,\,2M+4n-4),
\]
using \(nu\le2M-4+n\). For \(M=1,2\), factors 3 and 4 give isolating moduli \(3n+1,4n+1\) by the small case of Theorem~\ref{thm:maps}.

\lead{What is being saved.}
For \(n=100,\ M=8\) the minimum single factor is 100, requiring virtual length \(10{,}000\) in this scheme. Factors 2 and 3 with moduli 201 and 301 already isolate the sums, so the longer of the two runs has length 300. The first modulus has \(K=67>13\) even though it is divisible by three.

Each total can use three modular evaluations, one per ordinary sum. Thus the comparison allows six modular evaluations at two lengths, in place of three evaluations at a single length. Those solvers may have different depths, quantizers or scalar sets. Equation~\eqref{eq:cancel} alone gives no common network budget for both runs.

\refguide{\code{Adjacent.cancel}, \code{Adjacent.at\_row}, \code{Adjacent.total\_eq}, \code{Adjacent.two\_totals}, \code{Adjacent.avoid\_three}, \code{Adjacent.lengths}.}
\sect{Scope, prior work and verification}\label{sec:prior}
\lead{Earlier results.}
Volume II of \emph{Additive Matching}~\cite{repo} gives the replication identity, the three shifts, the position-free simulation and the resulting equivalence of eventual subpolynomial cost bounds for moduli \(n+1,n^3,n^4\). In~\eqref{eq:poly}, reducing \(v\) modulo \(r-1\) already recovers \(C^{(w)}\) whenever \(r-1>n^2\). The present problem asks for all factors that carry enough information. An earlier draft of this note gave the minimum for \(M\ge8\).

\lead{Two related ideas.}
The exclusion of tied indices in~\eqref{eq:poly} is an elementary instance of counting by identifying positions. Related transformations between injective and unrestricted counts appear in graph counting~\cite{cdm}. Here we must recover the value at one copy from one evaluation at a different factor. Bounding the number of opposite-side pairs and realizing the bound give the two directions.

The invariance of normalized attention under uniform replication appears in the replication direction of Zhang and Xie~\cite[Theorem~1]{zx} and under matching attention profiles in Gupta~\cite[Proposition~1]{gupta}. We use this property for a whole stack of position-free layers. It depends on the primitive. With equal logits and unit values, flooring each normalized probability to eighths gives total 1 for two rows and \(3/4\) for six rows. Quantizing the exact mean as in~\eqref{eq:head} preserves equality.

\lead{Limits.}
The collisions rule out decoders with the stated observations. A decoder with additional row information, nonuniform replication, or maps that mix the three sums poses a different problem. Theorem~\ref{thm:maps} requires isolation on every symbol triple. Theorem~\ref{thm:length} presumes a correct longer solver. None of these results bounds the depth needed by an unrestricted transformer or resolves the Match3 conjecture of~\cite{sht}.

\lead{Verification.}
OpenAI Codex prepared and reviewed this revision and developed the additional Lean proofs. The guides refer to Lean 4.24.0 with Mathlib v4.24.0. They include local extensions beyond the cited repository revision. The formal results include the joint characterization, the transfer and the two-total identity. Arithmetic examples and comparisons with the literature were checked separately. This review was automated.

\end{document}